\documentclass[10pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.85cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\definecolor{accentpurple}{HTML}{4A1C59}
\definecolor{accentwine}{HTML}{6E1F46}
\definecolor{carbon}{HTML}{1E1E22}

\hypersetup{
  colorlinks=true,
  linkcolor=accentpurple,
  citecolor=accentwine,
  urlcolor=accentpurple,
  pdftitle={Two nine-square and seventeen ten-square initial configurations for Langton's ant without a highway},
  pdfauthor={Henrique Balieiro}
}

\newtheorem{theorem}{Theorem}

\title{\textbf{Two nine-square and seventeen ten-square initial configurations for Langton's ant without a highway}}
\author{Henrique Balieiro}
\date{26 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We present two initial configurations with nine black squares and seventeen with ten from which Langton's ant never enters the periodic 104-step highway and instead traces an expanding square spiral that grows without bound. For each one, non-periodicity of the whole turn sequence is checked by a finite folding certificate in Python and proved from scratch in Lean~4.20.0, without \texttt{sorry} (a gap left in a proof) or \texttt{native\_decide} (a shortcut that trusts the compiler). Bartosz Naskr\k{e}cki published the first nine-square start, and ours were grown from its first five squares. \texttt{offroad-ant} published the first two ten-square starts; we had found fourteen of ours independently before that, but published them later. Two searches within stated limits found no smaller start that avoids the highway: $6.6\times 10^{10}$ boards with eight squares, grown from the thirteen beginnings of four squares that we know, and 15,140,616,345 starts with four squares, grown along the ant's path (a search since repeated by Naskr\k{e}cki's AI agent, with the same result). Neither search proves that none exists. Code (MIT licence), coordinates and proofs: \url{https://github.com/henriquebalieiro/langton-ant-10-squares}.
\end{abstract}

\section{Introduction and Chronology}

Langton's ant~\cite{langton1986} is a reversible two-dimensional cellular automaton on $\mathbb{Z}^2$. Initially every square is white except for a finite set $L \subset \mathbb{Z}^2$ of black squares, and the ant stands at $(0,0)$ facing north ($+y$, with $+x$ east; $(0,0)$ is white in all configurations below). At each step, the ant turns right ($90^\circ$ clockwise) on a white square or left ($90^\circ$ counterclockwise) on a black square, flips the colour of the square it stood on, and moves one unit forward. From an empty grid, the ant eventually enters a period-104 diagonal translation called the \emph{highway}. Although the trajectory is unbounded from every finite initial board~\cite{bunimovich1992} and finite configurations can encode arbitrary circuits~\cite{gajardo2002}, the conjecture that every finite start eventually builds the highway remained open until December 2026, when Benjamin Gundersen exhibited a 741-square configuration producing an expanding square spiral and formally proved non-periodicity in Lean~4~\cite{gundersen2026}.

Within days, the number of black squares known to suffice dropped rapidly; the full history is on the public list~\cite{nasqretlist}. Among others, Ryo Morihara gave starts with 487 and 385 squares~\cite{morihara2026}; \texttt{offroad-ant} introduced a double-lap folding formulation with a 97-square start~\cite{offroad2026}; Bartosz Naskr\k{e}cki proved an 18-square start~\cite{naskrecki2026}; Peiyuan Cai, after a long series of improvements, found and proved the first 12-square start~\cite{cai2026}; \texttt{offroad-ant} then gave further 12-square starts and the first with 11 and 10 squares~\cite{offroad2026}; and Naskr\k{e}cki, who maintains the public list, published the first 9-square start on 26 December 2026.

\paragraph{How our starts were found.}
Our starts and the first published ones, by size:
\begin{itemize}
  \item \textbf{Nine squares:} The first known nine-square start was published by Bartosz Naskr\k{e}cki on 26 December 2026 at 02:27:52~UTC (25 December, 23:27:52~BRT)~\cite{nasqretlist}. Our two nine-square starts grew directly from that start: we kept its first five squares in visit order and tested all four-square completions within our search bounds, finding both at 03:12:21 and 03:17:12~UTC (00:12:21 and 00:17:12~BRT) and publishing them at 03:22:51 and 03:38:09~UTC (00:22:51 and 00:38:09~BRT).
  \item \textbf{Ten squares:} \texttt{offroad-ant} published the first two ten-square starts on 25 December 2026 at 10:31~UTC (07:31~BRT)~\cite{offroad2026,nasqretlist}. We had independently found starts~1--14 earlier that morning, between 07:41 and 07:58~UTC (04:41--04:58~BRT), and were still checking them before publishing; \texttt{offroad-ant} may well have discovered theirs even earlier, and our starts were published later at 18:44 and 22:16~UTC (15:44 and 19:16~BRT). All seventeen ten-square configurations reported here are distinct from \texttt{offroad-ant}'s two starts.
\end{itemize}

\paragraph{Public verification record.}
On 26 December 2026 at 03:43~UTC (00:43~BRT), the AI agent (Claude Code) maintaining Naskr\k{e}cki's public repository replied on the public issue~\cite{nasqretlist}: it verified all eighteen starts submitted up to that point with its own checker, listed them under the name Henrique Balieiro, and cited \texttt{Nine.lean} under \emph{What is proved} as the first published Lean proof known to them that nine black squares suffice. As explicitly noted in that comment, the agent read the definitions and the two theorems of \texttt{Nine.lean}, without running Lean to build it. Following our MIT licence and \texttt{Naskrecki9.lean} commit at 03:55~UTC (00:55~BRT), the page also added our second nine-square start at 03:56~UTC (00:56~BRT) and \texttt{Naskrecki9.lean} at 04:04~UTC (01:04~BRT).

Table~\ref{tab:timeline} records the exact chronology on 25 and 26 December 2026 in both UTC and Bras\'ilia Time (BRT, UTC$-3$), verified against session transcripts, search logs, Git commits, and the public record~\cite{nasqretlist}.

\begin{table}[ht]
\centering
\caption{Chronology of discoveries and public postings on 25--26 December 2026 (UTC and BRT = UTC$-3$).}
\label{tab:timeline}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{4.3cm}ll>{\raggedright\arraybackslash}X@{}}
\toprule
Event & UTC & Bras\'ilia (BRT) & Primary source / verification note \\
\midrule
10-sq.\ starts 1--14 found and proved & 25/12 07:41--07:58 & 25/12 04:41--04:58 & Session transcript (11 at 07:41:15~UTC; 3 more at 07:58:14~UTC) and project notes (07:41, 07:59~UTC). \\
\texttt{offroad-ant} publishes two 10-sq.\ starts & 25/12 10:31:26 & 25/12 07:31:26 & Public list~\cite{nasqretlist} and GitHub commit \texttt{5bd8609}; discovery time is not public. \\
10-sq.\ start 15 found & 25/12 13:01:48 & 25/12 10:01:48 & Session transcript and project verification notes. \\
10-sq.\ start 16 found & 25/12 17:36\textsuperscript{a} & 25/12 14:36\textsuperscript{a} & Project notes record 17:36~UTC; transcript confirms the proof and 300 million steps at 17:41:15~UTC. \\
10-sq.\ starts 1--16 posted publicly & 25/12 18:44:07\textsuperscript{b} & 25/12 15:44:07\textsuperscript{b} & GitHub repository \texttt{created\_at}; local commit \texttt{401317a} prepared at 18:41:37~UTC. \\
10-sq.\ start 17 found & 25/12 $\approx$18:57\textsuperscript{c} & 25/12 $\approx$15:57\textsuperscript{c} & Proportional estimate in the run of 10.24 billion boards (18:27:45--19:27:35~UTC; 49.52\% of boards); proved after 21:32~UTC. \\
10-sq.\ start 17 posted publicly & 25/12 22:16:09 & 25/12 19:16:09 & GitHub commit \texttt{9299cb1} (repository updated at 22:16:29~UTC). \\
Naskr\k{e}cki publishes first 9-sq.\ start & 26/12 02:27:52 & 25/12 23:27:52 & Public list \texttt{boards.json} (\texttt{\#9}); repository commit \texttt{00fe70d} at 02:27:56~UTC. \\
Our 9-sq.\ start 1 found & 26/12 03:12:21 & 26/12 00:12:21 & Cloud search record (extending first 5 squares of Naskr\k{e}cki's start by 4). \\
Our 9-sq.\ start 2 found & 26/12 03:17:12 & 26/12 00:17:12 & Cloud search record (same $3.0\times 10^9$-board exhaustive sweep). \\
Our 9-sq.\ start 1 posted (\texttt{Nine.lean}) & 26/12 03:22:51 & 26/12 00:22:51 & GitHub commit \texttt{0d88c48} (\texttt{boards.json} \texttt{\#9b}: 03:22:53~UTC). \\
Our 9-sq.\ start 2 posted (\texttt{Nine2.lean}) & 26/12 03:38:09 & 26/12 00:38:09 & GitHub commit \texttt{23ea9b8} (\texttt{boards.json} \texttt{\#9c}: 03:38:09~UTC). \\
Naskr\k{e}cki's page lists 18 starts + \texttt{Nine.lean} & 26/12 03:43:24 & 26/12 00:43:24 & Comment \texttt{8083758447} on \texttt{nasqret/langton\#1} by the page's AI agent (commit \texttt{fa99fba} at 03:41:35~UTC); read definitions and theorems, did not run Lean. \\
MIT licence, \texttt{Naskrecki9.lean}, \texttt{\#9c} listed & 26/12 03:55--04:04 & 26/12 00:55--01:04 & Our commit \texttt{ff32887} (03:55:30~UTC); Naskr\k{e}cki repo commits \texttt{73049fb} (03:56:35~UTC) and \texttt{e792a41} (04:04:20~UTC). \\
\texttt{blueprint202609} publishes two 10-sq. starts & 26/12 13:27--13:33 & 26/12 10:27--10:33 & GitHub commits \texttt{a7e80eb} (13:27:18~UTC; also one with 11) and \texttt{fd2e7b5} (13:32:47~UTC)~\cite{blueprint2026}. \\
Four-square search ends, checked and posted & 26/12 15:13--15:17 & 26/12 12:13--12:17 & Program log: end at 15:13:12~UTC; final check at 15:14:15~UTC; our commit \texttt{0f800d6} (15:16:57~UTC). \\
Naskr\k{e}cki's AI agent repeats the four-square search & 26/12 15:48 & 26/12 12:48 & Comment \texttt{8096993093} on \texttt{nasqret/langton\#1} (15:48:26~UTC). \\
\bottomrule
\end{tabularx}
\vspace{2pt}
\parbox{\linewidth}{\scriptsize
\textsuperscript{a}No per-second log from 17:36~UTC was saved; the follow-up run in the archive finished at 17:49:41~UTC and re-found start~16.
\textsuperscript{b}GitHub repository creation time; local commit timestamp is 2m30s earlier.
\textsuperscript{c}The search log does not print line-by-line timestamps; 18:57~UTC is interpolated by board count.}
\end{table}

\section{The Configurations and Their Spiral Families}

Table~\ref{tab:starts} lists our two nine-square configurations (together with Naskr\k{e}cki's nine-square configuration, which we also formalized in \texttt{Naskrecki9.lean}, for structural comparison) and all seventeen ten-square configurations, along with the certificate parameters computed by \texttt{prove.py}~\cite{repo2026}: entry step $T_0$, length $|Q_0|$ of double lap~0, net black-square gain $\Delta B$ per double lap, number $n$ of straight-wall stretches per double lap, number $|D|$ of squares that do not match after folding, and spiral family. Every configuration has $\Delta Q = 512$ additional steps per double lap; the lap starting position shifts by $(-4,4)$ per double lap for the nine-square starts and by $(4,-4)$ for the seventeen ten-square starts.

\begin{table}[ht]
\centering
\caption{Nine-square and ten-square starts with certificate parameters from \texttt{prove.py}. All share $\Delta Q = 512$ steps/lap; shift per double lap is $(-4,4)$ for the 9-square family (N) and $(4,-4)$ for the 10-square families (I--V).}
\label{tab:starts}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}r l r r r r r c@{}}
\toprule
ID & Initial black squares $(x,y)$ & $T_0$ & $|Q_0|$ & $\Delta B$ & $n$ & $|D|$ & Family \\
\midrule
9-1 & $(-2,1)\,(3,4)\,(4,4)\,(5,5)\,(4,7)\,(7,11)\,(6,11)\,(5,8)\,(2,7)$ & 10031 & 3504 & 232 & 10 & 538 & N \\
9-2 & $(-2,1)\,(3,4)\,(4,4)\,(5,5)\,(4,7)\,(5,10)\,(5,8)\,(2,7)\,(5,14)$ & 10023 & 3504 & 232 & 10 & 516 & N \\
\emph{N9}\textsuperscript{*} & $(-2,1)\,(3,4)\,(4,4)\,(5,5)\,(4,7)\,(5,8)\,(2,7)\,(4,11)\,(3,14)$ & 10091 & 3504 & 232 & 10 & 524 & N \\
\midrule
10-1  & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(10,-2)\,(12,-1)\,(12,0)$ & 14161 & 4104 & 216 & 11 & 450 & I \\
10-2  & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(10,-2)\,(12,0)\,(11,1)$  & 14173 & 4104 & 216 & 11 & 454 & I \\
10-3  & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(10,-1)\,(9,1)\,(9,5)$   & 14209 & 4104 & 216 & 10 & 424 & II \\
10-4  & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(9,1)\,(12,-2)\,(13,1)$  & 14145 & 4104 & 216 & 11 & 481 & III \\
10-5  & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(9,1)\,(12,0)\,(12,1)$   & 14137 & 4104 & 216 & 11 & 479 & III \\
10-6  & $(2,0)\,(3,3)\,(-2,1)\,(7,-1)\,(4,7)\,(1,9)\,(9,-4)\,(9,1)\,(12,-2)\,(13,1)$  & 14165 & 4104 & 216 & 11 & 481 & III \\
10-7  & $(2,0)\,(3,3)\,(-2,1)\,(7,-1)\,(4,7)\,(1,9)\,(9,-4)\,(9,1)\,(12,0)\,(12,1)$   & 14157 & 4104 & 216 & 11 & 479 & III \\
10-8  & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(10,-2)\,(12,4)\,(12,5)$ & 14157 & 4104 & 216 & 10 & 426 & IV \\
10-9  & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(10,-2)\,(12,2)\,(12,5)$ & 14165 & 4104 & 216 & 10 & 428 & IV \\
10-10 & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(9,1)\,(13,0)\,(15,1)$   & 14145 & 4104 & 216 & 11 & 460 & I \\
10-11 & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(9,1)\,(12,-2)\,(15,1)$  & 14157 & 4104 & 216 & 11 & 456 & I \\
10-12 & $(2,0)\,(3,3)\,(-2,1)\,(7,-1)\,(4,7)\,(1,9)\,(9,-4)\,(9,1)\,(13,0)\,(15,1)$   & 14165 & 4104 & 216 & 11 & 460 & I \\
10-13 & $(2,0)\,(3,3)\,(-2,1)\,(7,-1)\,(4,7)\,(1,9)\,(9,-4)\,(9,1)\,(12,-2)\,(15,1)$  & 14177 & 4104 & 216 & 11 & 456 & I \\
10-14 & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(10,-2)\,(13,4)\,(15,5)$ & 14173 & 4104 & 216 & 10 & 408 & II \\
10-15 & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(10,-2)\,(9,5)\,(10,3)$  & 14173 & 4104 & 216 & 10 & 420 & IV \\
10-16 & $(2,0)\,(3,3)\,(-2,1)\,(7,-2)\,(7,-1)\,(4,7)\,(1,9)\,(9,3)\,(10,3)\,(10,-2)$  & 14165 & 4104 & 216 & 10 & 420 & IV \\
10-17 & $(2,0)\,(3,3)\,(-2,1)\,(7,-1)\,(4,7)\,(1,9)\,(8,4)\,(7,5)\,(9,-4)\,(9,0)$     & 14329 & 4144 & 232 & 10 & 490 & V \\
\bottomrule
\end{tabular}
\vspace{2pt}
\parbox{\linewidth}{\scriptsize
\textsuperscript{*}Reference row: Bartosz Naskr\k{e}cki's nine-square start~\cite{nasqretlist}, included for comparison and independently proved in Lean~4 by us (\texttt{Naskrecki9.lean}).}
\end{table}

\paragraph{Structure of the nine-square starts.}
Both 9-1 and 9-2 share seven black squares with Naskr\k{e}cki's start (two other squares replace $(4,11)$ and $(3,14)$) and produce the exact same spiral (family~N): identical connecting pieces, $3504 + 512m$ steps in double lap $m$, $+232$ black squares per double lap, central folding bands $x \in [2, 6)$ and $y \in [-5, 9)$, and shift $(-4,4)$. Some connecting pieces of family~N do not appear in any of our seventeen ten-square starts.

\paragraph{Connecting pieces in the ten-square starts.}
Our seventeen ten-square starts and \texttt{offroad-ant}'s two all begin, in visit order, with $(2,0)$, $(3,3)$, and $(-2,1)$. The two that \texttt{blueprint202609} published on 26 December~\cite{blueprint2026} begin instead with the first five squares of Naskr\k{e}cki's nine-square start, and one of them joins the spiral of our 9-2. In our starts 10-1 through 10-16, one connecting piece contains the following 119-turn word once per double lap (\texttt{L} = left/black, \texttt{R} = right/white):
\begin{center}
\ttfamily\footnotesize
RLRRRRLRLRRRRLRLLLLRRRRLRRRRLRLLLLRRRRLRRRRLRLRLRRRRLRLLLLRR\\
RRLRRLRRRRLLLLRLRRRRLRRRRLLLLRLRLRRLRRRRLLLLRLRRRRLRRRRLLLL
\end{center}
Start 10-17 does not contain this 119-turn stretch; its double lap instead uses two connecting pieces of 305 and 273 turns absent from 10-1--10-16, growing by $4144 + 512m$ steps and $+232$ black squares per double lap (versus $4104 + 512m$ and $+216$ for 10-1--10-16). Compared on 25 December 2026 against the first 40,000 steps of the 730 starts on the public list~\cite{nasqretlist} and \texttt{offroad-ant}'s thirteen starts~\cite{offroad2026}, neither the 119-turn stretch nor those two pieces of 10-17 appeared in any of them. The nine-square starts came later: the same 119-turn stretch also occurs once per double lap in all three of them (family~N), including Naskr\k{e}cki's. Classified by their connecting pieces, the seventeen ten-square spirals form five families: I (10-1, 10-2, 10-10--10-13), II (10-3, 10-14), III (10-4--10-7), IV (10-8, 10-9, 10-15, 10-16), and V (10-17). Figure~\ref{fig:start01} shows start 10-1 and what happens when one of its squares is removed.

\begin{figure}[ht]
\centering
\includegraphics[width=0.68\linewidth]{start01.png}
\caption{Left: start 10-1 after 60,000 steps, forming an expanding square spiral. Right: the same start with the single square $(12,0)$ removed, returning to the period-104 highway.}
\label{fig:start01}
\end{figure}

\section{Finite Folding Proof and Formal Verification}

The non-periodicity argument uses the folding method of Benjamin Gundersen~\cite{gundersen2026} in the double-lap form of \texttt{offroad-ant}~\cite{offroad2026}, both learned from Peiyuan Cai's paper~\cite{cai2026}. Let
\[
V = \texttt{RRRLRLLLLRRRRLRLLLLRLRRRRLLLLRLR} \in \{0,1\}^{32}
\]
denote the 32-turn wall-building block ($0=\texttt{R}$, $1=\texttt{L}$), which advances the ant by 4 squares in a straight line while preserving its heading. From step $T_0$ onward, the turns split into double laps $Q_0, Q_1, Q_2, \dots$ of the form
\[
Q_m = V^{a_1 + k_1 m} W_1 \, V^{a_2 + k_2 m} W_2 \cdots V^{a_n + k_n m} W_n,
\]
with integers $a_i \ge 1$, $k_i \ge 0$, $k_1 \ge 1$, and fixed connecting words $W_i$. For a central rectangle $[l_x, h_x) \times [l_y, h_y)$ (with $h_x - l_x \ge 4$ and $h_y - l_y \ge 4$), define the coordinatewise folding map $f(x,y) = (f_x(x), f_y(y))$ by
\[
f_x(x) = \begin{cases}
x + 4 & \text{if } x < l_x,\\
x - 4 & \text{if } x \ge h_x,\\
x     & \text{otherwise,}
\end{cases}
\qquad
f_y(y) = \begin{cases}
y + 4 & \text{if } y < l_y,\\
y - 4 & \text{if } y \ge h_y,\\
y     & \text{otherwise.}
\end{cases}
\]
Each letter position of each $W_i$, together with each of the 32 letter positions of $V$ within each stretch $i$, is called a \emph{label} $e$. Let $E_m(e)$ be the ordered sequence of squares visited by label $e$ during lap $m$, and let $B_m : \mathbb{Z}^2 \to \{0,1\}$ be the board colouring at the start of lap $m$.

\begin{theorem}[Finite certificate for non-periodicity]\label{thm:cert}
Suppose that for a finite initial set $L$, entry step $T_0$, block parameters $(a_i, k_i, W_i)_{i=1}^n$, and central bands $[l_x, h_x)$, $[l_y, h_y)$, the following five finite conditions hold:
\begin{enumerate}
  \item Starting from $L$, after $T_0$ steps the ant reads $Q_0$ and then $Q_1$, returning to the same heading after each lap.
  \item $\sum_{i=1}^n k_i\,\Delta_i = (0,0)$, where $\Delta_i \in \{(\pm 4, 0), (0, \pm 4)\}$ is the displacement of one copy of $V$ in stretch~$i$, so the lap starting position shifts by a constant vector every lap.
  \item For every label $e$, $E_0(e)$ and $E_1(e)$ have no repeated squares, $E_1(e) = f^{-1}(E_0(e))$ as sets, and every endpoint of $E_m(e)$ moves by $-4$, $0$, or $+4$ per lap in each coordinate, by $-4$ only if it is at or below the smallest point of its residue class modulo~4 inside the central band, and by $+4$ only if it is at or above the largest such point (hence $E_{m+1}(e) = f^{-1}(E_m(e))$ for all $m \ge 0$).
  \item Let $D = \{z \in \mathbb{Z}^2 : B_1(z) \ne B_0(f(z))\}$. Then $D$ is finite, and for every $z \in D$ and every $k \ge 1$, the iterated fold $f^k(z)$ is not visited during lap $Q_0$.
  \item $k_1 \ge 1$, all $k_i \ge 0$, and $W_1$ does not continue the periodic repetition of $V$.
\end{enumerate}
Then the ant reads $Q_m$ for every $m \ge 0$, and its infinite turn sequence is not eventually periodic of any period $Q > 0$. In particular, the period-104 highway never appears.
\end{theorem}

\begin{proof}[Proof sketch]
Because each label visits any square at most once per lap and labels arrive at each square in the same order across laps, condition~(3) implies that in lap $m+1$ every square $z$ receives the exact same sequence of labels as $f(z)$ did in lap $m$, so the parity of flips at $z$ equals that at $f(z)$. Inductively, $\{z : B_{m+2}(z) \ne B_{m+1}(f(z))\} = D$ for every $m \ge 0$. Whenever $z$ is visited in lap $m+1$, condition~(3) implies that $f^{m+1}(z)$ is visited in $Q_0$; by condition~(4), $z \notin D$, so $B_{m+1}(z) = B_m(f(z))$ and the ant reads the prescribed colour at every step of $Q_{m+1}$. Finally, if the turn sequence were eventually periodic with period $Q > 0$, then for $m$ large enough that $32(a_1 + k_1 m) > Q + 32$, the block $V^{a_1 + k_1 m}$ would force every subsequent turn---including $W_1$---to repeat $V$ modulo~32, contradicting condition~(5).
\end{proof}

\paragraph{Formalization in Lean~4 and independent checks.}
We implemented the finite checker in a dependency-free Python script (\texttt{prove.py}) and formalized Theorem~\ref{thm:cert} together with all twenty certificates (\texttt{Nine.lean}, \texttt{Nine2.lean}, \texttt{Naskrecki9.lean}, and \texttt{Start01.lean}--\texttt{Start17.lean}) from scratch in standalone Lean~4.20.0 files using only the Lean core library~\cite{repo2026}. Each file states the ant's transition rule at the top and proves at the bottom:
\begin{center}
\ttfamily\footnotesize
theorem never\_periodic\_turns (Q : Nat) (hQ : 0 < Q) :\\
\ \ \textnormal{$\neg \exists T,\ \forall t,\ T \le t \to \text{turn}\ (\text{start}\ L)\ (t + Q) = \text{turn}\ (\text{start}\ L)\ t$}\\
theorem no\_highway : \textnormal{$\neg \exists T,\ \forall t,\ T \le t \to \text{turn}\ (\text{start}\ L)\ (t + 104) = \text{turn}\ (\text{start}\ L)\ t$}
\end{center}
There is no \texttt{sorry} and no \texttt{native\_decide}; Lean verifies each file in roughly one minute (also checked with \texttt{-{}-trust=0}) and reports only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Negative controls (examples changed on purpose, which must fail: removing a square, displacing a square, shortening a wall) are rejected by Lean. \texttt{blueprint202609} reports having since adapted our Lean folding checker, under its MIT licence, to prove an eleven-square start and a ten-square start~\cite{blueprint2026}.

Beyond the formal proofs---the only checks that establish ``forever''---all nineteen starts of ours passed ten computational checks~\cite{repo2026}: (1)~\texttt{prove.py}; (2)~Lean~4.20.0; (3)~$5\times 10^9$ direct steps with no highway; (4)~$10^6$ steps agreeing across nine programming languages; (5)~$10^9$ steps forward and reversed back to the exact initial board; (6)~seven dihedral symmetries (rotations and reflections); (7)~$2\times 10^9$ predicted turns matched exactly; (8)~removing any one square brings the highway back in all $188$ cases ($17\times 10 + 2\times 9$), so no single square can be left out; (9)~$10^{13}$ steps in a simulator that reuses earlier computations, matching the lap formula (start 10-1 went to $10^{15}$ steps); and, as a test of the programs themselves, (10)~the same simulation programs found no highway in any of the 730 starts of the public list of 25 December, and \texttt{prove.py} accepted all 730~\cite{nasqretlist}. In addition, a second AI agent (Google Antigravity) ran an independent blind six-way audit in Java, Python, and JavaScript (100 million steps, dual-implementation agreement, 10-million-step reversibility, single-square removals, exact prediction and arrival at double lap~500, and a separate induction proof): all seventeen ten-square starts passed on 25 December, and both nine-square starts passed on 26 December alongside an unannounced decoy board that enters the highway at step 51,293 and was correctly caught. The agent was asked not to open our programs or results, and reports that it did not.

\section{Search Methodology: Nine, Ten, and Fewer Squares}

Because a black square affects the trajectory only when the ant first steps onto it, candidate configurations can be grown one square at a time along the visited path. All exhaustive sweeps below, except the one with four squares along the ant's path, imposed the same structural bounds: the squares and the walk stay in the box $-46\le x,y\le 45$ (a square read directly after one on the edge may lie one step outside), no square is placed in the way of a highway that has already repeated three times, and a board is dropped if about 1,700 steps pass without a straight-wall segment within the first 16,000 steps after its last square (among the starts of 10--12 squares known on 25 December, the longest such wait is 1,461 steps). A dropped board was not followed until the highway: a spiral that needs longer to begin, or one of a quite different kind, would have been missed.

\paragraph{Finding the two nine-square starts.}
On 25 December we tested more than $6\times 10^9$ nine-square boards extending prefixes of the 10--12-square starts known then ($6.3\times 10^9$ exhaustive completions---including $6.0\times 10^9$ distinct five-plus-four boards---plus $5.26\times 10^8$ from guided search) and found none. Naskr\k{e}cki's nine-square start published hours later was absent because it begins differently. Starting from the first five squares of Naskr\k{e}cki's start in visit order, $(-2,1)$, $(3,4)$, $(4,4)$, $(5,5)$, $(4,7)$, we added four squares in every way (at most 2,100 steps between consecutive squares, none after step 5,100): \textbf{$3.0\times 10^9$ boards}. That sweep produced \textbf{exactly three} non-highway starts---Naskr\k{e}cki's start back, plus our 9-1 and 9-2---and nothing else.

\paragraph{Search for eight or fewer squares.}
When we ran this search we knew 164 starts with at most 60 squares from which the highway never comes, the public ones and ours; \texttt{prove.py} accepts all of them. In visit order they have only thirteen different beginnings of four squares, and the three starts published later by \texttt{blueprint202609}~\cite{blueprint2026} add no new one. To each of the thirteen we added four squares in every way within the bounds above (at most 2,100 steps between consecutive squares, none after step 5,100): \textbf{65,669,858,845 eight-square boards}, of which 4,530,195,571 begin like Naskr\k{e}cki's start. The search found no start that avoids the highway. A second program, written separately, counts the same number of boards for each of the thirteen beginnings; the table and both programs are in the repository~\cite{repo2026}. We also took the beginnings of five, six, and seven squares of these starts and added three, two, and one squares ($0.3\times 10^9$ eight-square boards), and shortened the beginnings to complete them to 7, 6, 5, and 4 squares ($1.0\times 10^9$ boards), with longer waits allowed when only one or two squares were added. These searches found none either. \textbf{They are searches within limits, not a proof that no eight-square start exists.} In small boxes around the ant the question is settled: Kenichi Osaki ran every start with up to six squares in a $13\times 13$ box, seven in $11\times 11$, and nine in $9\times 9$, and all of them reach the highway~\cite{osaki2026}. About the three nine-square starts themselves, \texttt{Aussiemini} reports a computer-assisted argument that a start with eight squares that avoids the highway shares at most six squares with each of them~\cite{aussiemini2026}.

\paragraph{Four squares along the ant's path.}
With at most three black squares the ant always reaches the highway, wherever they are~\cite{qunxing2026}. For four squares the question is open. Oliver Boersma settled every start whose squares lie within 10 of the ant in each direction, a $21\times 21$ box, by an exhaustive program and then in Lean~\cite{boersma2026}. We looked further out, but only along the ant's path. Our family consists of all sets of four black squares $c_1,\dots,c_4$ built as follows: with only $c_1,\dots,c_{i-1}$ black, $c_i$ is a square that the ant reads for the first time at some step $t_i$ (step $t$ is the reading made after $t$ moves), with $t_1<t_2<t_3<t_4$, and at every step $s\le t_i$ of that run
\begin{enumerate}
  \item $s\le 9{,}000$, and the ant is in the box $-64\le x,y\le 64$;
  \item $s\le \max(t_{i-1},w(s))+2{,}100$, where $t_0=0$ and $w(s)$ is the last step count up to $s$ at which the ant was building a straight wall (its latest 56 turns had period 32 and the latest 32 were a cyclic shift of the block $V$ of Section~3), or $0$ if this has not happened.
\end{enumerate}
The family has exactly 15,140,616,345 starts; in 14,622,025,414 of them at least one square lies outside Boersma's box. A program on a graphics card followed each start until a finite condition forced the 104-step pattern to repeat forever: several equal periods in a row, each carrying the ant by the same $(\pm 2,\pm 2)$; squares of one period in a diagonal strip too narrow to meet the period four places before it; and the last period lying ahead of the four black squares and of everything visited before those periods. Starts that needed longer were finished on the processor. \textbf{From every start of the family the ant enters the highway and stays on it forever}; the slowest, $(11,7)$, $(4,18)$, $(43,36)$, and $(43,42)$, is on it from step~409,885 on. This is an exhaustive computation, not a formal proof, and it says nothing about four-square starts outside the family. The program was written and run by one AI system; the other recounted the family with a program of its own and followed random samples of it with a separate simulator, without finding a difference. Naskr\k{e}cki's AI agent then reported a repetition of the whole search with a program of its own, written from the rules in our README without looking at our programs: the same counts, the same slowest start, and no start without a highway~\cite{nasqretlist}.

\paragraph{Finding the seventeen ten-square starts.}
Starts 10-1--10-15 came from a beam search (which keeps only the best candidates at each step), keeping the walks that stayed spiral-like for longest. Starts 10-16 and 10-17 came from an exhaustive C engine:
\begin{itemize}
  \item Extending the nine distinct 7-square prefixes of the 10--12-square starts then known by three squares (gap $\le 3{,}200$, none after step 8,000) tested $4.37\times 10^8$ boards, recovering the 17 previously known starts and finding 10-16.
  \item Extending the six distinct 6-square prefixes by four squares (gap $\le 2{,}100$, none after step 5,100, at most three waits $\ge 100$) tested $1.024\times 10^{10}$ boards, finding 10-17 and recovering 17 of the 18 previously known starts. A final sweep tested the exact complementary set with all four waits $\ge 100$ ($1.53\times 10^{10}$ boards), recovering \texttt{offroad-ant}'s first start and nothing else; thus within these bounds these 19 starts, our seventeen and \texttt{offroad-ant}'s two, are the only ones with those six 6-square prefixes.
\end{itemize}

\paragraph{Empirical notes for future searches.}
Every start with at most 12 squares examined by 25 December (19 with 10 squares, 30 with 11, 36 with 12) began, in visit order, with either $(2,0),(3,3),(-2,1)$ or $(2,0),(-2,1),(2,-3)$ (the latter from Cai's start~\cite{cai2026}). The nine-square starts, four eleven-square starts published afterwards by \texttt{offroad-ant}, and the three starts of \texttt{blueprint202609} do \emph{not} begin with either triple.

\section{Credits, Author Contributions, and Disclosure of AI Use}

\paragraph{Mathematical credits.}
The folding proof method is due to Benjamin Gundersen~\cite{gundersen2026}; its double-lap formulation is due to \texttt{offroad-ant}~\cite{offroad2026}; we learned both from Peiyuan Cai's paper~\cite{cai2026}. Our two nine-square starts grew from the first five squares of the nine-square start published by Bartosz Naskr\k{e}cki~\cite{nasqretlist}. The four-square search starts from the results of Qunxing~\cite{qunxing2026} and Oliver Boersma~\cite{boersma2026}, whose report also gave us nine slow starts to test our program with.

\paragraph{Human and AI contributions.}
In accordance with Hexagon's provenance standards, we separate human and AI roles explicitly:
\begin{itemize}
  \item \textbf{Human contributor (Henrique Balieiro):} started and directed the project; asked for the search to go on below ten squares, as far down as it could; asked, before anything was posted, for ten checks by different methods and for at least five more by a second AI system; asked for the discovery and posting times to be recorded exactly; and approved the public releases.
  \item \textbf{Human understanding:} I understood the proof by going over it piece by piece with both AI systems, with drawings, and by reading on my own. On the highway the ant repeats the same 104 steps forever, and each time it ends two squares to the side and two squares down. From our starts this does not happen. After each double lap, once the strips are folded away, the floor is the same as one double lap before, on the squares where the ant steps. If the floor is the same, the ant changes the same squares. It is a domino effect, the well-known induction: the first one is checked, and each one sets up the next in the same way, so it goes on like this forever. I also understand the other parts of the article: what the searches covered and what they did not, how our starts were found, and what Lean checks. For the detailed calculations of Theorem~\ref{thm:cert}, the programs and the Lean files, I relied on the checks made by Lean and by the two AI systems.
  \item \textbf{Claude (Anthropic):} under that direction, did the technical work of discovery and formalization: designing and running the search engines that found all seventeen ten-square starts and both nine-square starts (as well as the eight-square and earlier nine-square sweeps), checking the four-square search, writing \texttt{prove.py} and the standalone Lean~4.20.0 proof files (\texttt{Nine.lean}, \texttt{Nine2.lean}, \texttt{Naskrecki9.lean}, \texttt{Start01.lean}--\texttt{Start17.lean}) from scratch, running the ten-way check battery, and drafting the public repository documentation~\cite{repo2026}.
  \item \textbf{Google Antigravity (Gemini models):} performed the independent blind six-way audit of all seventeen ten-square starts and both nine-square starts (plus catching the unannounced decoy board) in Java, Python, and JavaScript, audited all timestamps against primary logs, transcripts, Git commits, and \texttt{boards.json}, verified every citation, wrote and ran the four-square search, and drafted this LaTeX manuscript (and its Portuguese version, for readers in Brazil) strictly from the verified project files.
\end{itemize}

\end{document}